\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Aut}{\operatorname{Aut}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\begin{document}
\title{The transformation groups of the Kolakoski sequence}
\hypersetup{pdftitle={The transformation groups of the Kolakoski sequence},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 3, 28 December 2026}
\maketitle
\begin{abstract}
MacAulay studied the finite groups $K_n$ that are generated by the actions of the letters $p$ and $q$ in the iterated run-length decoding of sequences of length $n$, as in the Kolakoski sequence. For odd $p+q$, MacAulay defined a second family of groups $J_n$ by a recursion with congruence conditions, showed that $K_n$ is a subgroup of $J_n$, and conjectured that both are equal. We prove this conjecture. Hence the order of $K_n$ is $2^{\lceil(2^n+3n)/6\rceil}$. The first public proof that we know of is due to Paglino, who made it public in a repository six days before the first version of this note; our proof is different and was found independently. We also show that the limit group defined by MacAulay is the inverse limit of these groups, that it is a weakly regular branch group, and that its Hausdorff dimension is $1/6$. These results, except for the last one, are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $p$ and $q$ be positive integers. A sequence $s$ over $\{p,q\}$ and a letter $x$ define a new sequence over $\{p,q\}$: its first letter is $x$, and the lengths of its runs are the terms of $s$. If this operation is repeated $n$ times with the first letters $x_1,\dots,x_n$, then the letters that would come next in the $n$ steps are again a sequence of length $n$. So $s$ acts on $\{p,q\}^n$. These actions were used by Shen \cite{sh} and others to study the Kolakoski sequence, and MacAulay \cite{ma} studied the finite group $K_n=K_n^{p,q}$ that is generated by the actions $[p]_n$ and $[q]_n$ of the two letters. It is a group of automorphisms of the binary tree of depth $n$.

We write an automorphism of the tree of depth $n+1$ as $(f,u,v)$, where $f\in\{0,1\}$ tells if the two subtrees are exchanged, and $u,v$ are automorphisms of the tree of depth $n$. The product is
\[
(0,u,v)(g,u',v')=(g,uu',vv'),\qquad (1,u,v)(g,u',v')=(1+g,uv',vu').
\]
Then $[p]_0=[q]_0=1$ and \cite[Definition~5]{ma}
\begin{equation}\label{eq:gen}
[p]_{n+1}=\bigl(1,[p]_n^{\,p},[q]_n^{\,p}\bigr),\qquad [q]_{n+1}=\bigl(1,[p]_n^{\,q},[q]_n^{\,q}\bigr).
\end{equation}
From now on we assume that $p+q$ is odd. MacAulay defined groups $J_n=J_n^{p,q}$ by recursion. For $n\ge3$ the group $J_n$ consists of all $g=(f,g_L,g_R)$ with $g_L,g_R\in J_{n-1}$ and
\[
\Delta_{n-1}(g_L)=\Phi\bigl(\Delta_{n-1}(g_R)\bigr),
\]
where $\Delta_{n-1}$ is a homomorphism from $J_{n-1}$ to the dihedral group of order $2^{\lfloor (n-1)/2\rfloor+1}$ and $\Phi$ is an involution of this group. The maps $\Delta_n$ are defined together with homomorphisms $\psi_n\colon J_n\to\mathbb Z/2^{\lfloor n/2\rfloor}$, and we recall them in Section~\ref{sec:J}. MacAulay proved that $K_n\subseteq J_n$ \cite[Theorem~2]{ma} and that $|J_n|=2^{\lceil(2^n+3n)/6\rceil}$ \cite[Corollary~2]{ma}, and conjectured that both groups are equal. MacAulay verified this for $n\le12$ and $(p,q)\in\{(1,2),(3,2)\}$ by computing the order of $K_n$.

\begin{theorem}[{\cite[Conjecture~1]{ma}}]\label{thm:main}
Let $p+q$ be odd. Then $K_n=J_n$ for all $n\ge1$. In particular, $|K_n|=2^{\lceil(2^n+3n)/6\rceil}$.
\end{theorem}

MacAulay also defined a group $J_\infty$ of automorphisms of the infinite binary tree by the same conditions over the $2$-adic integers \cite[Definition~13]{ma}. The paper says that it seems likely that $J_\infty$ is the inverse limit of the groups $J_n$, and that it seems to be a weakly regular branch group. Both are true. The generators $[p]_n$ are compatible with the restriction to smaller $n$, so they define an automorphism $[p]$ of the infinite tree, and similarly $[q]$. A group $G$ of automorphisms of the infinite binary tree is \emph{weakly regular branch} if it is transitive on every level and has a subgroup $B\ne1$ such that $(0,u,v)\in B$ for all $u,v\in B$ (see \cite{bgs}).

\begin{theorem}\label{thm:lim}
Let $p+q$ be odd.
\begin{enumerate}
\item[(a)] $J_\infty$ is the inverse limit of the groups $J_n$, and it is the closure of the group generated by $[p]$ and~$[q]$.
\item[(b)] $J_\infty$ is a weakly regular branch group.
\item[(c)] The Hausdorff dimension of $J_\infty$ in the automorphism group of the infinite binary tree is $1/6$.
\end{enumerate}
\end{theorem}

\subsection*{Earlier work of Paglino}
Theorem~\ref{thm:main} was proved before us by Paglino \cite{pa}. As far as we know, this is the first public proof. It has been in the repository \cite{par} since 20 December 2026 (commit \texttt{3b998f71}), and the first version of this note is from 26 December 2026. We found our proof independently, before we searched for earlier work, and did not know this one. Versions~1 and~2 of this note said that we had found no earlier proof. This was wrong: our search had listed the repository, but we did not open it.

The two proofs are different. Paglino compares the orders of the two groups: by Goursat's lemma, the stabilizer of the first level in $K_n$ is a fibre product of two copies of $K_{n-1}$ over a common quotient. By a bound for the exponents of the groups $K_m$, this quotient is a quotient of the dihedral group of order $2^{\lfloor(n-1)/2\rfloor+1}$. Hence $|K_n|\ge|J_n|$, and the inclusion $K_n\subseteq J_n$ of MacAulay gives the equality. Here we show instead that $K_{n+1}$ contains $N_n\times N_n$ for an explicit normal subgroup $N_n$ of $K_n$, and we lift the elements of $J_n$ one level at a time.

Paglino also proved a theorem that we do not have \cite[Theorem~3]{pa}: for all $p,q$ with odd $p+q$, the closures of the groups generated by $[p]$ and $[q]$ are conjugate to each other by automorphisms of the infinite tree that commute with the exchange of the two subtrees of the root, and each closure contains a dense, finitely generated, amenable subgroup (in the repository since 22 December 2026, commit \texttt{99c34052}; for $\{p,q\}=\{1,2\}$ since 21 December, \cite[Theorem~6.7 and Corollary~6.8]{pag}). By Theorem~\ref{thm:lim}(a) these closures are the groups $J_\infty$.

For $\{p,q\}=\{1,2\}$, parts of Theorem~\ref{thm:lim} were also in the repository before this note. A note of 20 December 2026 \cite[Corollary~3.1]{pag} shows that the group generated by $[1]$ and $[2]$, without the closure, is weakly regular branch over the derived subgroup of the stabilizer of the first level. The statement for the closure follows from this. Theorem~1 of \cite{pae} (24 December 2026) shows that the closure is the limit group of MacAulay, and the text after it notes that this also follows from the theorem on the finite groups and compactness; this is part~(a). The value $1/6$ of the Hausdorff dimension is stated without proof in a file of 19 December 2026 (\path{programme/walls/NOTE.md}, commit \texttt{d7fa0052}), and it follows from part~(a) and the order of $K_n$.

\subsection*{Formalization and idea of the proof}
Theorem~\ref{thm:main} and the parts (a) and (b) of Theorem~\ref{thm:lim} are formalized in Lean~4. The idea of the proof is as follows. The group $K_n$ is generated by an element $y$ and the exchange $\sigma$ of the two subtrees. If $N_n$ is the kernel of the largest quotient of $K_n$ in which $\sigma$ inverts $y$, then $N_n\times N_n\subseteq K_{n+1}$. So we have to show that this dihedral quotient is not larger than the image of $\Delta_n$, that is, to bound the order of $y$ modulo $N_n$. This order can only double in every second step.

\section{The groups \texorpdfstring{$K_n$}{K\_n}}
Let $n\ge1$. We write
\[
\sigma=(1,1,1),\qquad y=y_n=\bigl(0,[p]_{n-1},[q]_{n-1}\bigr),\qquad a=[p]_n=y^p\sigma,\quad b=[q]_n=y^q\sigma,
\]
and we omit the index $n$ if it is clear. The equations for $a$ and $b$ are \eqref{eq:gen}. The order of every element is a power of $2$, and $p-q$ and $p+q$ are odd. So there is an integer $c$ with $y=y^{c(p-q)}=(ab^{-1})^c$, and hence $K_n$ is generated by $y$ and $\sigma$. Let
\[
\zeta=\zeta_n=(y\sigma)^2,
\]
let $N_n$ be the normal closure of $\zeta$ in $K_n$, and let $L_n=[N_n,K_n]$. Then $L_n\subseteq N_n$, both are normal in $K_n$, and $\zeta$ is central modulo $L_n$. In $K_n/L_n$ we have $\sigma y\sigma=y^{-1}\zeta$, and therefore for all integers $i,j$
\begin{equation}\label{eq:calc}
(y^i\sigma)^2=\zeta^i,\qquad [y^i\sigma,y^j\sigma]=y^{2(i-j)}\zeta^{j-i}.
\end{equation}
Here $[g,h]=ghg^{-1}h^{-1}$. In particular, every element of $K_n$ is congruent to some $y^i\zeta^j\sigma^e$ modulo $L_n$, and $e\in\{0,1\}$ is its first component. So the elements with first component $0$ commute modulo $L_n$.

For automorphisms $u,v$ of the tree of depth $n$ we write $(u,v)$ for $(0,u,v)$. Then $y_{n+1}=(a,b)$, and conjugation by $\sigma$ exchanges $u$ and $v$ in $(u,v)$. Since $K_n$ is generated by $a$ and $b$, and $(a,b),(b,a)\in K_{n+1}$, we have
\begin{equation}\label{eq:proj}
\text{for every $u\in K_n$ there is a $v\in K_n$ with $(u,v)\in K_{n+1}$.}
\end{equation}

\begin{lemma}\label{lem:step}
Let $n\ge1$.
\begin{enumerate}
\item[(a)] $(u,v)\in K_{n+1}$ for all $u,v\in N_n$.
\item[(b)] $(u,v)\in L_{n+1}$ for all $u,v\in L_n$.
\end{enumerate}
\end{lemma}
\begin{proof}
By conjugation with $\sigma$ it suffices to consider the elements $(1,v)$.

(a) Let $c$ be as above. The element $\bigl((a,b)(b,a)^{-1}\bigr)^c=(y,y^{-1})$ is in $K_{n+1}$, and so is
\[
(y,y^{-1})^{-p}(a,b)=(\sigma,y^{p+q}\sigma).
\]
Its square is $\bigl(1,(y^{p+q}\sigma)^2\bigr)$. By \eqref{eq:proj} the set $R$ of all $v\in K_n$ with $(1,v)\in K_{n+1}$ is a normal subgroup of $K_n$. In $K_n/R$ the involution $\sigma$ inverts $y^{p+q}$. Since $p+q$ is odd, $y$ is a power of $y^{p+q}$, so $\sigma$ inverts $y$. Hence $\zeta\in R$, and $N_n\subseteq R$.

(b) $L_n$ is generated by the commutators $[z,u]$ with $z\in N_n$ and $u\in K_n$. By (a) and \eqref{eq:proj} there is a $v$ such that $(1,z)$ and $(v,u)$ are in $K_{n+1}$. Their commutator is $(1,[z,u])$, and it is in $L_{n+1}$, because both elements have first component $0$ and such elements commute modulo $L_{n+1}$.
\end{proof}

\begin{lemma}\label{lem:order}
For $n\ge1$ we have
\[
\zeta_n^{\,2^{\lfloor(n-1)/2\rfloor}}\in L_n,\qquad y_n^{\,2^{\lfloor n/2\rfloor}}\in L_n .
\]
\end{lemma}
\begin{proof}
We have $y_1=1$ and $y_2=(\sigma,\sigma)$, which commutes with $\sigma$. So $\zeta_1=1$ and $\zeta_2=y_2^2=1$. This proves the lemma for $n\le2$. We show for $n\ge1$ and $m\ge1$:
\begin{enumerate}
\item[(i)] If $\zeta_n^m\in L_n$, then $y_{n+1}^{2m}\in L_{n+1}$.
\item[(ii)] If $\zeta_n^{2m}\in L_n$ and $y_n^{2m}\in L_n$, then $\zeta_{n+1}^{2m}\in L_{n+1}$.
\end{enumerate}
From this the lemma follows by induction. For $n+1\ge3$ in place of $n$ we use (i) with $m=2^{\lfloor(n-1)/2\rfloor}$ for the second claim and (ii) with $2m=2^{\lfloor n/2\rfloor}$ for the first claim.

(i) By \eqref{eq:calc}, $a^{2m}\equiv\zeta^{pm}$ and $b^{2m}\equiv\zeta^{qm}$ modulo $L_n$. So both are in $L_n$, and $y_{n+1}^{2m}=(a^{2m},b^{2m})\in L_{n+1}$ by Lemma~\ref{lem:step}(b).

(ii) By \eqref{eq:calc} and the assumption, and since $p-q$ is odd, we have
\[
[a,b]^{m}\equiv y^{2m(p-q)}\zeta^{m(q-p)}\equiv\zeta^m\pmod{L_n},
\]
and hence $[b,a]^m\equiv\zeta^{-m}$. The commutator $\bigl[(a,b),(b,a)\bigr]=\bigl([a,b],[b,a]\bigr)$ is in $L_{n+1}$. So Lemma~\ref{lem:step}(b) gives $(\zeta^m,\zeta^{-m})\in L_{n+1}$, and $(\zeta^m,\zeta^m)\in L_{n+1}$ since $\zeta^{2m}\in L_n$. On the other hand, $\zeta_{n+1}=y_{n+1}\cdot\sigma y_{n+1}\sigma=(a,b)(b,a)$, and the two factors commute modulo $L_{n+1}$. So
\[
\zeta_{n+1}^{2m}\equiv(a,b)^{2m}(b,a)^{2m}=(a^{2m}b^{2m},b^{2m}a^{2m})\pmod{L_{n+1}} .
\]
Both components are congruent to $\zeta^{(p+q)m}\equiv\zeta^m$ modulo $L_n$, because $p+q$ is odd. So $\zeta_{n+1}^{2m}\equiv(\zeta^m,\zeta^m)\equiv1$.
\end{proof}

\section{The groups \texorpdfstring{$J_n$}{J\_n}}\label{sec:J}
We recall the definitions in \cite[Section~3.2]{ma}. Let $s=p+q$ and $d=p-q$. For $g=(f,g_L,g_R)$ we write $g_f=f$. For $t\ge0$ let $D(t)$ be the dihedral group of the pairs $(f,x)$ with $f\in\{0,1\}$ and $x\in\mathbb Z/2^t$, with the product $(f,x)(f',x')=(f+f',x+(-1)^fx')$, and let $\Phi(f,x)=(f,fsd-x)$. All elements $g$ of depth $1$ are in $J_1$, with $\psi_1(g)=0$ and $\Delta_1(g)=(g_f,0)$. The group $J_2$ consists of the $g$ with $g_L=g_R$, and $\psi_2(g)=g_{Lf}$ and $\Delta_2(g)=(g_f,\psi_2(g))$. For $n\ge3$ the group $J_n$ is defined as in the introduction, and
\begin{align*}
&\text{$n$ odd:}&\psi_n(g)&=\frac{\psi_{n-1}(g_L)+\psi_{n-1}(g_R)}s,&\Delta_n(g)&=\bigl(g_f,\psi_{n-1}(g_L)-\psi_{n-1}(g_R)\bigr),\\
&\text{$n$ even:}&\psi_n(g)&=\frac{2\bigl(\psi_{n-2}(g_{LL})+\psi_{n-2}(g_{RL})\bigr)-g_{Lf}\,sd}{s^2},&\Delta_n(g)&=\bigl(g_f,s\psi_n(g)-2\psi_{n-1}(g_R)\bigr),
\end{align*}
with values of $\psi_n$ in $\mathbb Z/2^{\lfloor n/2\rfloor}$ and of $\Delta_n$ in $D(\lfloor n/2\rfloor)$. MacAulay proved that $J_n$ is a group, that $\psi_n$ and $\Delta_n$ are homomorphisms \cite[Theorem~1]{ma}, that $K_n\subseteq J_n$, and that $\psi_n(y)=1$, $\Delta_n(y)=(0,d)$, and $\Delta_n(\sigma)=(1,0)$ \cite[Theorem~2]{ma}.

\begin{lemma}\label{lem:ker}
The kernel of the restriction of $\Delta_n$ to $K_n$ is $N_n$.
\end{lemma}
\begin{proof}
$\Delta_n(y\sigma)=(1,d)$ has order $2$, so $\Delta_n(\zeta)=1$ and $N_n$ is contained in the kernel. Let $z\in K_n$ with $\Delta_n(z)=1$. Modulo $N_n$ we have $z\equiv y^i\sigma^e$ with $e\in\{0,1\}$. So $\Delta_n(y^i\sigma^e)=(e,id)=1$, and hence $e=0$ and $2^{\lfloor n/2\rfloor}\mid i$, because $d$ is odd. By Lemma~\ref{lem:order} we have $y^i\in L_n\subseteq N_n$, and so $z\in N_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have to show that $J_n\subseteq K_n$, and we use induction on $n$. For $n=1$ both groups consist of $1$ and $\sigma$. For $n=2$ both consist of the four elements $(f,u,u)$. Let $n\ge3$ and $g\in J_n$. Since $\sigma\in K_n\subseteq J_n$, we may assume that $g=(u,v)$. By the induction hypothesis $u,v\in K_{n-1}$. By \eqref{eq:proj} there is a $v'\in K_{n-1}$ with $(u,v')\in K_n\subseteq J_n$. The definition of $J_n$ gives $\Phi(\Delta_{n-1}(v))=\Delta_{n-1}(u)=\Phi(\Delta_{n-1}(v'))$. So $z=v'^{-1}v$ is in the kernel of $\Delta_{n-1}$, and $z\in N_{n-1}$ by Lemma~\ref{lem:ker}. By Lemma~\ref{lem:step}(a) we have $(1,z)\in K_n$, and $g=(u,v')(1,z)\in K_n$.
\end{proof}

\section{The limit group}
Let $T$ be the infinite binary tree. For $g\in\Aut T$ let $g|_n$ be the automorphism of the tree of depth $n$ that is induced by $g$, and we also use the notation $(f,g_L,g_R)$ for $g$. The definition of $J_\infty$ in \cite{ma} is as follows. An element $g$ is in $J_\infty$ if and only if there are functions $\psi$ and $\Delta$ on the vertices of $T$, with values $\psi(x)\in\mathbb Z_2$ and $\Delta(x)=(f(x),\psi(x_L)-\psi(x_R))$, such that $s\,\psi(x)=\psi(x_L)+\psi(x_R)$ and $\Delta(x_L)=\Phi(\Delta(x_R))$ for all vertices $x$. Here $x_L$ and $x_R$ are the children of $x$, $f(x)$ is the first component of the automorphism that $g$ induces at $x$, and $\Phi(f,z)=(f,fsd-z)$.

\begin{proof}[Proof of Theorem~\ref{thm:lim}(a)]
Let $g\in J_\infty$ with the function $\psi$, and let $x$ be a vertex. If we add $s\psi(x_L)=\psi(x_{LL})+\psi(x_{LR})$ and $s\psi(x_R)=\psi(x_{RL})+\psi(x_{RR})$ and use the condition $\Delta(x_L)=\Phi(\Delta(x_R))$, then we obtain
\[
s^2\psi(x)=2\bigl(\psi(x_{LL})+\psi(x_{RL})\bigr)-f(x_L)\,sd .
\]
In particular, $\psi(x)\equiv f(x_L)\pmod2$, and $s\psi(x)-2\psi(x_R)=\psi(x_L)-\psi(x_R)$. So by induction on $n$ the element that $g$ induces on the tree of depth $n$ below $x$ is in $J_n$, with $\psi_n$ and $\Delta_n$ equal to the reductions of $\psi(x)$ and $\Delta(x)$ modulo $2^{\lfloor n/2\rfloor}$. For the root $x$ this means that $g|_n\in J_n$ for all $n$.

Conversely, let $g|_n\in J_n$ for all $n$. The restriction $J_{n+1}\to J_n$ is well defined and surjective, because by Theorem~\ref{thm:main} the groups are generated by $[p]_n$ and $[q]_n$. For $h\in J_{n+1}$ we have $\psi_{n+1}(h)\equiv\psi_n(h|_n)$ modulo $2^{\lfloor n/2\rfloor}$: both sides are homomorphisms, and they have the values $p$ and $q$ at the generators \cite[Theorem~2]{ma}. For a vertex $x$ let $g_x$ be the automorphism that $g$ induces below $x$. By the definition of $J_n$ we have $g_x|_n\in J_n$ for all $n\ge2$. So the limit $\psi(x)=\lim_n\psi_n(g_x|_n)$ exists in $\mathbb Z_2$. The equations for odd $n$ in the definition of $\psi_n$, $\Delta_n$, and $J_{n+1}$ imply in the limit that $s\psi(x)=\psi(x_L)+\psi(x_R)$ and $\Delta(x_L)=\Phi(\Delta(x_R))$. Hence $g\in J_\infty$.

So $J_\infty$ is the inverse limit of the groups $J_n=K_n$. It is closed, and the group generated by $[p]$ and $[q]$ has the same image $K_n$ on every level. So this group is dense in $J_\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lim}(b)]
The group $K_1$ is transitive on the first level. By \eqref{eq:proj} the stabilizer of a vertex of the first level in $K_{n+1}$ induces the group $K_n$ below this vertex. So by induction $K_n$ is transitive on level $n$, and $J_\infty$ is transitive on every level.

Let $B$ be the set of all $g\in J_\infty$ with $g|_n\in L_n$ for all $n\ge1$. The restriction $K_{n+1}\to K_n$ maps $y$ to $y$ and $\sigma$ to $\sigma$, so it maps $L_{n+1}$ onto $L_n$. So $B$ is the inverse limit of the groups $L_n$, and it maps onto every $L_n$. If $u,v\in B$, then $(u,v)|_1=1$ and $(u,v)|_{n+1}=(u|_n,v|_n)\in L_{n+1}$ for all $n\ge1$ by Lemma~\ref{lem:step}(b). So $(u,v)\in B$. The group $B$ is normal in $J_\infty$, because $L_n$ is normal in $K_n$ for all $n$; some authors include this in the definition. Finally, by Lemma~\ref{lem:order} every element of $K_n/L_n$ is of the form $y^i\zeta^j\sigma^e$ with $0\le i<2^{\lfloor n/2\rfloor}$, $0\le j<2^{\lfloor(n-1)/2\rfloor}$, and $e\in\{0,1\}$. So $|K_n/L_n|\le2^n$. Since $|K_5|=2^8$, we have $L_5\ne1$ and hence $B\ne1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lim}(c)]
The Hausdorff dimension of a closed subgroup $G$ of $\Aut T$ is the lower limit of $\log|G|_n|/\log|\Aut T|_n|$ for $n\to\infty$, where $|_n$ denotes the image on the tree of depth $n$ \cite{bv}. We have $|\Aut T|_n|=2^{2^n-1}$, and by Theorem~\ref{thm:main} the image of $J_\infty$ has the order $2^{\lceil(2^n+3n)/6\rceil}$. The quotient $\lceil(2^n+3n)/6\rceil/(2^n-1)$ converges to $1/6$.
\end{proof}

\section{Formalization}
\begin{sloppypar}
Theorem~\ref{thm:main} and Theorem~\ref{thm:lim}(a) and~(b) are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. We use the definitions, and the proofs of \cite[Theorems~1 and~2]{ma} and of the order of $J_n$, from the formalization of \cite{ma} in the repository formal-papers-2026 of Google DeepMind \cite{fp}. There the conjecture is stated as the proposition \texttt{EqualSubgroupsConjecture}, and it is proved for $n\le3$. The definition of $J_\infty$ is also from there, and the definition of weakly regular branch groups is from the library that this formalization uses. Our files are in the directory \path{kolakoski-group} of the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{aa74e342ecdf6fb5f867c1478e74703c94e5f3e4}). The main statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
-- from formal-papers-2026:
def EqualSubgroupsConjecture : Prop :=
  forall (p q : Nat), 0 < p -> 0 < q ->
    forall (hpq : Odd (p + q)) (n : Nat), 1 <= n ->
      KGroup p q n = JGroup p q hpq n

-- proved here:
theorem macaulay_conjecture : EqualSubgroupsConjecture

theorem card_KGroup (h : Odd (p + q)) (n : Nat) (hn : 1 <= n) :
    Nat.card (KGroup p q n) = 2 ^ jGroupExp n

lemma orders (h : Odd (p + q)) (n : Nat) :
    ((yK h n * fK h n) ^ 2) ^ 2 ^ (n / 2) in LL (yK h n) (fK h n) /\
    yK h n ^ 2 ^ ((n + 1) / 2) in LL (yK h n) (fK h n)

lemma LL_pair (h : Odd (p + q)) (n : Nat) {u v : KGroup p q (n + 1)}
    (hu : u in LL (yK h n) (fK h n)) (hv : v in LL (yK h n) (fK h n)) :
    exists w in LL (yK h (n + 1)) (fK h (n + 1)),
      (w : AutOp (n + 2)) = wreathMkOp 0 u v

theorem mem_JInfty_iff (h : Odd (p + q)) (g : TreeAutOp) :
    g in JInftySubgroup p q <->
      forall n, truncOpHom n g in JGroup p q h n

theorem JInfty_generators (h : Odd (p + q)) :
    exists a in JInftySubgroup p q, exists b in JInftySubgroup p q,
      (forall n, truncOpHom n a = genP p q n) /\
      (forall n, truncOpHom n b = genQ p q n) /\
      IsClosed (JInftySubgroup p q : Set TreeAutOp) /\
      forall n, forall k in JGroup p q h n,
        exists w in Subgroup.closure {a, b}, truncOpHom n w = k

theorem JInfty_weakly_regular_branch (h : Odd (p + q)) :
    TreeAut.IsWeaklyRegularBranch (JInftySubgroup p q).unop
\end{verbatim}
}
\begin{sloppypar}
The names are in the namespace \texttt{KolGroup}. Here \texttt{yK h n} and \texttt{fK h n} are $y$ and $\sigma$ in $K_{n+1}$, \texttt{LL} is the group $L_{n+1}$, and \texttt{jGroupExp n} is $(2^n+3n+1)/6$ for odd $n$ and $(2^n+3n+2)/6$ for even $n$, which is equal to $\lceil(2^n+3n)/6\rceil$. So \texttt{orders} is Lemma~\ref{lem:order}, and \texttt{LL\_pair} is Lemma~\ref{lem:step}(b). \texttt{truncOpHom n g} is $g|_n$, and \texttt{genP p q n} and \texttt{genQ p q n} are $[p]_n$ and $[q]_n$. In \cite{fp} the automorphisms act from the right, so \texttt{TreeAutOp} is the opposite of the usual group of tree automorphisms, and \texttt{unop} translates between them. Theorem~\ref{thm:lim}(c) is not formalized. In the formal proof of (b) we show $B\ne1$ in a different way: if $L_4=1$, then $K_3$ would be commutative, which leads to $y_2=1$.
\end{sloppypar}

{\raggedright The files are \path{Proofs/KgAlg.lean}, \path{Proofs/KgMain.lean}, and \path{Proofs/KgLimit.lean}. The file \path{Proofs/Check/KgLimit.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.\par}

Paglino also reports a Lean~4 proof of Theorem~\ref{thm:main} and of the conjugacy of the closures \cite[Section~7]{pa}. It is separate work, and we have not checked it.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Version~1 was reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}